\documentclass[11pt]{article}
\usepackage[a4paper,margin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,enumitem}
\usepackage{microtype,needspace}
\usepackage[hidelinks]{hyperref}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{problem}[theorem]{Problem}
\newcommand{\F}{\mathbb F_2}
\newcommand{\C}{\mathcal C}
\newcommand{\D}{\mathcal D}
\newcommand{\one}{\mathbf 1}
\newcommand{\rank}{\operatorname{rank}}

\title{Equality in the Gao--Ma bound for cliques in critical graphs}

\author{Zhou Guofei\footnote{Email: gfzhou@nju.edu.cn}
\\
{\small School of Mathematics, Nanjing University, Nanjing 210093, China}
 }

\date{}
\begin{document}
\maketitle
\begin{abstract}
Let $t_{k-1}(G)$ be the number of cliques of order $k-1$ in $G$.
We prove that an $n$-vertex $k$-critical graph with $n>k\ge4$ satisfies
$t_{k-1}(G)\le n-k+2$ unless it is the join of $K_{k-3}$ and an odd
cycle of length at least five. This determines all equality cases in the
bound $t_{k-1}(G)\le n-k+3$ of Gao and Ma; the case $k=4$ is due to
Abbott and Zhou. More precisely, if the union of the $(k-1)$-cliques has
$m$ vertices and $c\ge1$ connected components, then every nonexceptional
graph satisfies $t_{k-1}(G)\le m-c(k-2)$. Recursion on clique links
also bounds the number of $(k-1)$-cliques containing a prescribed
subclique. For every $k\ge4$, a construction attains the bound $m-k+2$
with $m<n$.
\end{abstract}


\section{Introduction}
All graphs are finite and simple. A graph $G$ is \emph{$k$-critical} if
$\chi(G)=k$ and every proper subgraph is $(k-1)$-colorable. Write $t_j(G)$
for the number of vertex subsets inducing $K_j$.
Gallai's conjecture concerns the number of $(k-1)$-cliques in a
$k$-critical graph on $n$ vertices (see Jensen and Toft~\cite[Section~5.9]{JT}
for the early history). Su~\cite[Theorem~1]{SuComplete} proved the upper
bound $n-k+3$ for $4\le k\le7$ and $n>k$. Gao and Ma~\cite{GM} proved that every $n$-vertex $k$-critical graph with
$n>k\ge4$ satisfies
\begin{equation}\label{eq:GM}
 t_{k-1}(G)\le n-k+3.
\end{equation}
They asked for a characterization of the extremal graphs when $k\ge5$
and stated their belief that the examples below are the only extremal
graphs when $n-k+3$ is odd.
For vertex-disjoint graphs $F,H$, their \emph{join} $F\vee H$ adds all edges
between the factors. We call $K_{k-3}\vee C_{2r+1}$, $r\ge2$, a
\emph{generalized odd wheel}. These graphs attain~\eqref{eq:GM}.

For $k=4$, Abbott and Zhou~\cite{AZ} already showed that the only equality
cases are odd wheels, as explicitly recalled by Gao and Ma~\cite{GM}.
We settle the remaining cases $k\ge5$ by improving~\eqref{eq:GM} by one
outside the family of generalized odd wheels.

Gao and Ma adjoin $k-3$ unit vectors from a specially chosen
$(k-1)$-clique to the clique incidence vectors over $\F$. In Claim~3 of their
proof~\cite{GM}, they count incidences modulo two in the common color
class of the endpoints of a deleted edge. We use the same count to pass
an odd incidence relation supported on a subset $R$ of a clique to the
link of a vertex $v\in R$, where its support becomes $R\setminus\{v\}$.
Iteration excludes such relations when $|R|\le k-3$
(Lemma~\ref{lem:oddsmall}). Toggling the fixed clique in an even relation
then reduces it to the odd case. Thus we may adjoin \emph{any} $k-2$ unit
vectors from \emph{any} fixed $(k-1)$-clique while preserving independence
(Lemma~\ref{lem:augment}). We apply this in each component of the clique
union to obtain the following bound.

\begin{theorem}\label{thm:main}
Let $G$ be an $n$-vertex $k$-critical graph, where $n>k\ge4$, and assume
that $G$ is not isomorphic to $K_{k-3}\vee C_{2r+1}$ for any $r\ge2$. Then
\begin{equation}\label{eq:global}
 t_{k-1}(G)\le n-k+2.
\end{equation}
Moreover, suppose $t_{k-1}(G)>0$, and let $H$ be the union, as subgraphs,
of all $(k-1)$-cliques of $G$. If $m=|V(H)|$ and $c$ is the number of
connected components of $H$, then
\begin{equation}\label{eq:local-components}
 t_{k-1}(G)\le m-c(k-2).
\end{equation}
In particular,
\begin{equation}\label{eq:local}
 t_{k-1}(G)\le m-k+2.
\end{equation}
\end{theorem}

\begin{corollary}\label{cor:equality}
For an $n$-vertex $k$-critical graph $G$ with $n>k\ge4$, equality
$t_{k-1}(G)=n-k+3$ holds if and only if $n-k+3$ is odd and
\begin{equation}\label{eq:wheel}
 G\cong K_{k-3}\vee C_{n-k+3}.
\end{equation}
\end{corollary}

To make the recursion possible, we work in an auxiliary class closed
under clique links. Proposition~\ref{prop:aux-independent} extends the
independence theorem of Abbott and Zhou (Lemma~\ref{lem:AZ}) to every
member of this class, including its noncritical members.
In~\eqref{eq:local-components}, $c$ also counts the components of the
intersection graph of the large cliques, since every edge of $H$ lies in
one of these cliques.
When $s=n-m$ vertices lie in no large clique,~\eqref{eq:local} becomes
$t_{k-1}(G)\le n-k+2-s$. Example~\ref{ex:local} attains this local bound
with $m<n$. Sharpness of the global nonexceptional bound for prescribed
$(n,k)$ remains a separate question; see Section~\ref{sec:consequences}.

Section 2 records preliminary facts. Section 3 introduces the auxiliary
class and its links. Sections 4 and 5 prove the incidence exclusion and
the main results. Section~\ref{sec:consequences} gives consequences,
a sharpness example, and further questions. Appendix A gives an independent
structural proof of the global equality classification for $k=5$.

\section{Notation and preliminary results}
For a graph $H$ and $q\ge2$, put
\[
 \C_q(H)=\{T\subseteq V(H):H[T]\cong K_q\}.
\]
For $X\subseteq V(H)$, let $a_X\in\F^{V(H)}$ be its vertex incidence
vector, and put $e_v=a_{\{v\}}$. All vector sums and dependencies are
over $\F$. Let $B_q(H)$ be the matrix with rows $a_T$, $T\in\C_q(H)$.
We use $\D_{q+1}$ for the auxiliary graph class, to distinguish it from
the incidence matrix.

We use the next two results in the forms stated as Lemmas 3 and 4 of
Gao and Ma~\cite{GM}. Here $\ell\ge3$, and containment means containment
as a subgraph, not necessarily an induced subgraph.
\begin{lemma}[Stiebitz~\cite{St}]\label{lem:St}
Let $k\ge4$. If a $k$-critical graph $G$ contains $K_{k-3}\vee C_\ell$,
then $G\cong K_{k-3}\vee C_\ell$ and $\ell$ is odd.
\end{lemma}
\begin{lemma}[Abbott and Zhou~\cite{AZ}]\label{lem:AZ}
Let $k\ge4$, and let $G$ be a $k$-critical graph containing no subgraph
$K_{k-3}\vee C_\ell$ for any $\ell\ge3$. The incidence vectors of all $(k-1)$-cliques in $G$
are linearly independent over $\F$.
\end{lemma}
If $uv\in E(G)$, every proper $(k-1)$-coloring of $G-uv$ gives $u,v$ the
same color; otherwise it would color $G$. Also, if $n>k$, then $G$
contains no $K_k$, since that would be a proper $k$-chromatic subgraph.

\begin{lemma}\label{lem:critical}
Let $q\ge2$, and let $H$ be a nonempty graph without isolated vertices.
If $H$ is not $q$-colorable but $H-e$ is $q$-colorable for every edge $e$,
then $H$ is $(q+1)$-critical.
\end{lemma}
\begin{proof}
Recoloring one endpoint of a deleted edge with a new color shows that
$\chi(H)\le q+1$, hence $\chi(H)=q+1$. For a vertex $v$, choose an incident
edge $e$; then $H-v\subseteq H-e$ is $q$-colorable. Every proper subgraph
is contained in a graph obtained by deleting an edge or a vertex.
\end{proof}

\Needspace{12\baselineskip}
\section{An auxiliary class and its clique links}
For $q\ge2$, let $\D_{q+1}$ consist of the nonempty simple graphs $H$
satisfying:
\begin{enumerate}[label=\arabic*.,nosep]
\item $H$ has no isolated vertices, and each edge belongs to a $q$-clique;
\item $H$ contains no $K_{q-2}\vee C_\ell$, for any $\ell\ge3$;
\item for every $ab\in E(H)$, $H-ab$ has a proper coloring with at most
$q$ colors in which $a,b$ receive the same color.
\end{enumerate}
Here $K_0\vee C_\ell=C_\ell$, so the members of $\D_3$ are forests
without isolated vertices. Members of $\D_{q+1}$ need not be critical
or have chromatic number $q+1$.

Let $H\in\D_{q+1}$, and let $S$ be a clique contained in some
$T_0\in\C_q(H)$, with $s=|S|\le q-2$. Define the \emph{clique link}
\begin{equation}\label{eq:link}
 H_S=\bigcup_{\substack{T\in\C_q(H)\\ S\subseteq T}}H[T\setminus S],
 \qquad H_\varnothing=H.
\end{equation}
This is a union of subgraphs, including their vertices and edges; it may
be smaller than the induced common neighborhood of $S$.

\begin{lemma}\label{lem:link}
With this notation, $H_S\in\D_{q-s+1}$. The map $T\mapsto T\setminus S$
is a bijection between the $q$-cliques of $H$ containing $S$ and the
$(q-s)$-cliques of $H_S$.
\end{lemma}
\begin{proof}
The graph $H_S$ is a nonempty union of cliques of order $q-s\ge2$, so it
has the required edge coverage and no isolated vertices. Every vertex
of $H_S$ is adjacent in $H$ to all of $S$. A copy of
$K_{q-s-2}\vee C_\ell$ in $H_S$, together with $S$, would therefore give
a forbidden $K_{q-2}\vee C_\ell$ in $H$.

For $ab\in E(H_S)$, take a coloring of $H-ab$ from condition 3. The
vertices of $S$ have $s$ distinct colors, none appearing on $H_S$, since
all edges from $S$ to $H_S$ are present. Its restriction to $H_S-ab$ uses
at most $q-s$ colors and still gives $a,b$ the same color.

Every $q$-clique containing $S$ gives a $(q-s)$-clique in $H_S$.
Conversely, if $U$ is a $(q-s)$-clique of $H_S$, all its vertices are
adjacent to $S$, so $S\cup U$ is a $q$-clique of $H$. This holds even if
the edges of $U$ enter the union through different original cliques.
\end{proof}

\section{Excluding odd incidence relations}
\begin{lemma}\label{lem:oddzero}
Let $H\in\D_{q+1}$. No odd-cardinality family $\mathcal F\subseteq\C_q(H)$
satisfies
\begin{equation}\label{eq:oddzero}
 \sum_{T\in\mathcal F}a_T=0.
\end{equation}
\end{lemma}
\begin{proof}
If $H$ is $q$-colorable, every $q$-clique meets each color class exactly
once. Summing the coordinates of~\eqref{eq:oddzero} on any color class
gives $|\mathcal F|\equiv0\pmod2$, a contradiction.
If $H$ is not $q$-colorable, Lemma~\ref{lem:critical} makes it
$(q+1)$-critical. This is impossible for $q=2$, since $H$ is then a forest.
For $q\ge3$, condition 2 and Lemma~\ref{lem:AZ} give independence of all
$q$-clique vectors, again excluding~\eqref{eq:oddzero}.
\end{proof}
In this proof, Lemma~\ref{lem:AZ} is applied to an auxiliary graph only
after its criticality has been established.

\medskip
\noindent\textbf{Color-class count.}
Fix $vx\in E(H)$, choose a coloring of $H-vx$ as in condition~3, and let
$C$ be the common color class of $v,x$. For any $\mathcal F\subseteq\C_q(H)$,
write $d_{\mathcal F}(vx)$ for the number of its cliques containing $vx$.
Then, as an integer identity,
\begin{equation}\label{eq:class-count}
 \sum_{T\in\mathcal F}|T\cap C|=|\mathcal F|+d_{\mathcal F}(vx).
\end{equation}
Indeed, an intact $q$-clique uses all $q$ colors and meets $C$ once.
A clique containing $vx$ meets $C$ exactly at $v,x$. Gao and Ma use this
distinction modulo two in the proof of Claim~3~\cite{GM}. Su also uses a
coloring of an edge-deleted graph, restricting it to a neighborhood in
the proof of Theorem~1~\cite[p.~191]{SuComplete}.

\begin{proposition}\label{prop:aux-independent}
For every $q\ge2$ and every $H\in\D_{q+1}$, the rows of $B_q(H)$ are
linearly independent over $\F$.
\end{proposition}
\begin{proof}
Induct on $q$. When $q=2$, the graph $H$ is a forest. Any nonempty
family of its edges has a vertex of degree one in their union, and hence
has nonzero incidence sum.

Let $q\ge3$, and suppose a nonempty family $\mathcal F\subseteq\C_q(H)$
has zero incidence sum. Lemma~\ref{lem:oddzero} implies that
$|\mathcal F|$ is even. For every edge $vx$, summing the zero relation
on the class $C$ in~\eqref{eq:class-count} gives
$0\equiv|\mathcal F|+d_{\mathcal F}(vx)\equiv d_{\mathcal F}(vx)\pmod2$.
Choose a vertex $v$ belonging to a selected clique. The nonempty family
$\{T\setminus\{v\}:T\in\mathcal F,\ v\in T\}$ consists of distinct
$(q-1)$-cliques in $H_{\{v\}}\in\D_q$. Its incidence sum has coordinate
$d_{\mathcal F}(vx)\equiv0$ at each vertex $x$ of the link. This is a
nonempty zero relation, contradicting the induction hypothesis.
\end{proof}

\begin{lemma}\label{lem:oddsmall}
Let $H\in\D_{q+1}$, let $T_0\in\C_q(H)$, and let $R\subseteq T_0$ with
$0\le |R|\le q-2$. No odd-cardinality family
$\mathcal F\subseteq\C_q(H)$ satisfies
\begin{equation}\label{eq:oddsmall}
 \sum_{T\in\mathcal F}a_T=a_R.
\end{equation}
\end{lemma}
\begin{proof}
Induct on $|R|$, simultaneously for all admissible $q,H$.
The case $R=\varnothing$ is Lemma~\ref{lem:oddzero}. Otherwise choose
$v\in R$, and put
\begin{equation}\label{eq:Fv}
 \mathcal F_v=\{T\setminus\{v\}:T\in\mathcal F,\ v\in T\}.
\end{equation}
The $v$-coordinate of~\eqref{eq:oddsmall} shows that $|\mathcal F_v|$ is
odd. Lemma~\ref{lem:link} makes these distinct $(q-1)$-cliques of
$H_{\{v\}}\in\D_q$.

For $x\in V(H_{\{v\}})$, apply~\eqref{eq:class-count} to $vx$. Summing
\eqref{eq:oddsmall} over $C$ and using that $|\mathcal F|$ is odd gives
$1+d_{\mathcal F}(vx)\equiv |R\cap C|\pmod2$. Since $v\in R\subseteq T_0$,
every vertex of $R\setminus\{v,x\}$ remains adjacent to $v$ in $H-vx$.
Thus $R\cap C$ consists of $v$ and, if $x\in R$, also $x$. It follows that
\begin{equation}\label{eq:edgeparity}
 d_{\mathcal F}(vx)\equiv\one_{\{x\in R\setminus\{v\}\}}\pmod2.
\end{equation}
The left side is precisely the $x$-coordinate of the incidence sum of
$\mathcal F_v$. Every vertex of $R\setminus\{v\}$ belongs to the link,
since it lies in $T_0\setminus\{v\}$. Thus, on the entire vertex set of
$H_{\{v\}}$,
\begin{equation}\label{eq:linksum}
 \sum_{U\in\mathcal F_v}a_U=a_{R\setminus\{v\}}.
\end{equation}
Its support is contained in the $(q-1)$-clique $T_0\setminus\{v\}$ and
has order at most $(q-1)-2$. The induction hypothesis applies, since the
support size has decreased by one, giving a contradiction.
\end{proof}
Successive links turn~\eqref{eq:oddsmall} into an odd zero sum of
$(q-|R|)$-clique vectors. The inequality $q-|R|\ge2$ keeps the terminal
graph within the auxiliary classes. The fixed containing clique $T_0$
ensures both the adjacency used in~\eqref{eq:edgeparity} and survival of the
remaining support at every step.

\section{The dimension bound and the extremal graphs}
\begin{lemma}\label{lem:augment}
Let $H\in\D_{q+1}$. Fix $T_0\in\C_q(H)$ and $X\subsetneq T_0$. Then
\begin{equation}\label{eq:augment}
 \{a_T:T\in\C_q(H)\}\cup\{e_x:x\in X\}
\end{equation}
is linearly independent.
\end{lemma}
\begin{proof}
A nontrivial dependency would give
\begin{equation}\label{eq:depend}
 \sum_{T\in\mathcal F}a_T=a_R,
 \qquad \mathcal F\subseteq\C_q(H),\quad R\subseteq X.
\end{equation}
Proposition~\ref{prop:aux-independent} and independence of the unit
vectors imply $\mathcal F,R\ne\varnothing$.
If $|\mathcal F|$ is odd, summing all coordinates gives
$|R|\equiv q\pmod2$. Since $|R|\le q-1$, we have $|R|\le q-2$, contrary
to Lemma~\ref{lem:oddsmall}.
If $|\mathcal F|$ is even, the same sum makes $|R|$ positive and even,
so $|R|\ge2$. Toggle $T_0$, setting
$\mathcal F'=\mathcal F\mathbin\triangle\{T_0\}$. This family is odd and
\begin{equation}\label{eq:toggle}
 \sum_{T\in\mathcal F'}a_T=a_R+a_{T_0}=a_{T_0\setminus R}.
\end{equation}
Since $R\subseteq X\subsetneq T_0$ and $|R|\ge2$, the right side has
support between $1$ and $q-2$, again contrary to Lemma~\ref{lem:oddsmall}.
\end{proof}

The size condition in Lemma~\ref{lem:augment} is best possible:
if $X=T_0$, then $a_{T_0}=\sum_{x\in T_0}e_x$ is a dependency.

\begin{theorem}\label{thm:aux-bound}
Let $H\in\D_{q+1}$ have $m$ vertices and $c$ connected components. Then
\begin{equation}\label{eq:aux-bound}
 t_q(H)\le m-c(q-1).
\end{equation}
\end{theorem}
\begin{proof}
Every connected component $H_i$ belongs to $\D_{q+1}$: the coverage and
forbidden-subgraph conditions are inherited, and the required coloring
of $H_i-ab$ is the restriction of one of $H-ab$. Each $H_i$ contains a
$q$-clique. Adjoin $q-1$ unit vectors from one such clique to its clique
rows and apply Lemma~\ref{lem:augment}. This gives
$t_q(H_i)+q-1\le |V(H_i)|$. Summing over the components proves the result.
\end{proof}
The bound is attained in the auxiliary class by a disjoint union of
$c$ copies of $K_q$: this graph lies in $\D_{q+1}$ and has $m=cq$ and
$t_q=c$.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Put $q=k-1$. By Lemma~\ref{lem:St}, $G$ contains no $K_{q-2}\vee C_\ell$
for any $\ell\ge3$: such a subgraph would force $G$ itself to be a
generalized odd wheel, since $n>k$ excludes $\ell=3$.
If $t_q(G)=0$,~\eqref{eq:global} is immediate. Otherwise put
\begin{equation}\label{eq:core}
 H=\bigcup_{T\in\C_q(G)}G[T].
\end{equation}
The graph $H$ has $m$ vertices, no isolated vertices, and the required
clique coverage. It inherits the forbidden-subgraph condition. For
$ab\in E(H)$, restrict a proper $q$-coloring of $G-ab$ to $H-ab$; its
endpoints have the same color. Consequently $H\in\D_{q+1}$.
The $q$-cliques of $H$ are exactly those of $G$: every original clique
is included in the union, and $H$ is a subgraph of $G$.
Theorem~\ref{thm:aux-bound} now gives
\begin{equation}\label{eq:dimension}
 t_q(G)+c(q-1)\le m\le n.
\end{equation}
Substituting $q=k-1$ proves~\eqref{eq:local-components}; since $c\ge1$,
it also proves~\eqref{eq:local} and~\eqref{eq:global}.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:equality}]
If $t_{k-1}(G)=n-k+3$, Theorem~\ref{thm:main} forces $G$ to be a
generalized odd wheel. Its cycle length is $n-(k-3)=n-k+3$, necessarily
odd. Conversely, for $G=K_{k-3}\vee C_\ell$ with $\ell\ge5$ odd, each
$(k-1)$-clique consists of the complete factor and one cycle edge. Thus
\begin{equation}\label{eq:wheelcount}
 t_{k-1}(G)=\ell=|V(G)|-k+3.
\end{equation}
These joins are $k$-critical: their chromatic number is $(k-3)+3=k$.
Deleting a vertex, or an edge within either factor, lowers it by at least
one. If a cross edge $xy$ is deleted, color the complete factor minus $x$
with $k-4$ colors, the cycle minus $y$ with two different colors, and
assign one additional common color to $x,y$. This colors $G-xy$ with
$k-1$ colors. Every proper subgraph is therefore $(k-1)$-colorable.
\end{proof}

\begin{corollary}\label{cor:even}
If $n>k\ge4$ and $n-k+3$ is even, every $n$-vertex $k$-critical graph
satisfies $t_{k-1}(G)\le n-k+2$.
\end{corollary}
\begin{proof}
A generalized odd wheel has an odd value of $n-k+3$, so
Theorem~\ref{thm:main} applies.
\end{proof}

\section{Consequences, local sharpness, and further questions}
\label{sec:consequences}
Throughout this section $G$ satisfies the nonexceptional hypotheses of
Theorem~\ref{thm:main}, and $q=k-1$. When cliques are present, let $H$ be
the union in~\eqref{eq:core}, let $m=|V(H)|$, and let $c$ be the number
of connected components of $H$.

\subsection{Cliques containing a prescribed subclique}
For a clique $S$ of order $s\le k-3$ contained in a $q$-clique, let
$t_q(G;S)$ be the number of $q$-cliques containing $S$. Define
\[
 m_S=\left|\bigcup_{\substack{T\in\C_q(G)\\S\subseteq T}}
                   (T\setminus S)\right|,
\]
and let $c_S$ be the number of connected components of the link $H_S$.
For $S=\varnothing$, these are $m_S=m$ and $c_S=c$.

\begin{corollary}\label{cor:link-count}
With this notation,
\begin{equation}\label{eq:link-count}
 t_q(G;S)\le m_S-c_S(k-s-2).
\end{equation}
In particular, if $v$ belongs to a $q$-clique and $d_H(v)$ is its degree
in the clique union $H$, then
\begin{equation}\label{eq:vertex-count}
 t_q(G;\{v\})\le d_H(v)-k+3\le d_G(v)-k+3.
\end{equation}
\end{corollary}
\begin{proof}
By Lemma~\ref{lem:link}, $H_S\in\D_{q-s+1}$ and
$t_q(G;S)=t_{q-s}(H_S)$. Apply Theorem~\ref{thm:aux-bound} to $H_S$.
For $S=\{v\}$, the vertices of $H_S$ are exactly the neighbors of $v$
in $H$, because every edge of $H$ belongs to a $q$-clique. Thus
$m_S=d_H(v)$, and $c_S\ge1$ gives~\eqref{eq:vertex-count}.
\end{proof}
When $s=k-3$, the link is a forest without isolated vertices, so
\eqref{eq:link-count} is an equality: $t_q(G;S)=m_S-c_S$.

\subsection{Incidence expansion and representatives}
For a nonempty clique family $\mathcal F$, let $c(\mathcal F)$ be the
number of components of its intersection graph: the vertices are the
members of $\mathcal F$, and two members are adjacent when they intersect.
Thus distinct components of this intersection graph have disjoint vertex
unions in $G$.

\begin{corollary}\label{cor:expansion}
For every nonempty $\mathcal F\subseteq\C_q(G)$,
\begin{equation}\label{eq:expansion}
 \left|\bigcup_{T\in\mathcal F}T\right|
 \ge |\mathcal F|+(k-2)c(\mathcal F).
\end{equation}
Moreover, after deleting any set $X\subseteq V(G)$ of at most $k-2$
vertices, there are pairwise distinct representatives $v_T\in T\setminus X$,
one for every $T\in\C_q(G)$.
\end{corollary}
\begin{proof}
In each intersection component, Lemma~\ref{lem:augment} lets us adjoin
$k-2$ unit vectors from one clique to the rows of that component. Its
vertex union therefore has at least $k-2$ more vertices than cliques.
The unions are disjoint, giving~\eqref{eq:expansion}. After deleting $X$,
every nonempty subfamily still covers at least as many vertices as it has
cliques, so Hall's theorem~\cite{Hall} gives the representatives.
\end{proof}

\subsection{Parity extensions and local equality}
Write $B=B_q(H)$ and $t=t_q(G)$. Proposition~\ref{prop:aux-independent}
and Theorem~\ref{thm:aux-bound} give
\begin{equation}\label{eq:kernel}
 \dim\ker B=m-t\ge c(k-2).
\end{equation}

\begin{proposition}\label{prop:extensions}
Fix a $q$-clique $T_0$. The image of coordinate restriction from
$\ker B$ to $\F^{T_0}$ is exactly
\[
 E(T_0)=\left\{b\in\F^{T_0}:\sum_{v\in T_0}b_v=0\right\}.
\]
Each $b\in E(T_0)$ has exactly $2^{m-t-k+2}$ extensions to a labeling of
$V(H)$ whose sum on every $q$-clique is zero.
Consequently, $t=m-k+2$ if and only if every even-sum labeling of one
fixed $q$-clique has a unique such extension.
\end{proposition}
\begin{proof}
Let $X$ consist of all but one vertex of $T_0$. By Lemma~\ref{lem:augment},
appending the rows $e_x$ for $x\in X$ to $B$ gives rank $t+q-1$. Hence,
for any prescribed values on $X$, the system $Bz=0$ with those values has
\begin{equation}\label{eq:extension-count}
 2^{m-(t+q-1)}=2^{m-t-k+2}
\end{equation}
solutions. The row $a_{T_0}$ forces the remaining value to make the sum on
$T_0$ even, so these are exactly the extensions of the corresponding
$b\in E(T_0)$.
\end{proof}
On $V(G)$ the $n-m$ uncovered coordinates are free, giving $2^{n-t-k+2}$
extensions. On $V(H)$, prescribing even-sum labels on one clique in each
component gives $2^{m-t-c(k-2)}$ extensions by multiplication. Uniqueness
for these prescriptions is equivalent to equality in~\eqref{eq:local-components}.

\subsection{The local bound can be sharp with uncovered vertices}
\begin{example}\label{ex:local}
For every $k\ge4$ there is a nonexceptional $k$-critical graph with
$m=k<n$ and $t_{k-1}(G)=2=m-k+2$.
\end{example}
\begin{proof}
Let $F$ be a triangle-free $4$-critical graph. Such a graph exists by
taking a minimal non-$3$-colorable subgraph of a triangle-free
$4$-chromatic graph from Mycielski's construction~\cite{Myc}.
Take a disjoint $K_4$ with vertices $u,a,c,d$, and an edge $vb$ of $F$.
Delete $ua$ and $vb$, identify $u$ with $v$ to a vertex $z$, and add $ab$.
Denote this Haj\'os join~\cite{Hajos} by $J$.

For completeness, $J$ is $4$-critical. A $3$-coloring would force $z,a$
to have the same color in $K_4-ua$, and $z,b$ the same color in $F-vb$,
contrary to the new edge $ab$. Deleting $ab$ allows these two colorings
to be combined. If a surviving edge in one factor is deleted instead,
use a $3$-coloring of that original factor with this edge deleted,
and a $3$-coloring of the other factor with its joining edge deleted.
In the first factor, the deleted edge is not the joining edge, so the
joining edge is still present and its endpoints must receive different
colors. In the second factor, the joining edge has been deleted and its
endpoints must receive the same color: otherwise this coloring would
$3$-color the original $4$-critical factor. Restrict the first coloring
to the subgraph with its joining edge also removed, and permute colors
in one factor so that the two colorings agree at $z$. Exactly one of
$a,b$ then has the color of $z$, so the new edge $ab$ is properly colored.
Thus each edge-deleted graph is $3$-colorable, and $J$ has no isolated vertices;
Lemma~\ref{lem:critical} applies.

The only triangles in $J$ are $zcd$ and $acd$. Indeed, the $F$ side
contains no triangle, and the sole edge between the two sides apart from
$z$ is $ab$; it lies in no triangle because $za,zb$ are absent.
Now set $G=K_{k-4}\vee J$, interpreting $K_0\vee J=J$.
The join is $k$-critical. To check a deleted cross edge $xy$, use disjoint
palettes on $K_{k-4}-x$ and $J-y$, and one further common color on $x,y$;
deletions within a factor follow from its criticality. For $k=4$ this
reduces to $J$ itself.

Since $J$ has clique number three, the $(k-1)$-cliques of $G$ are exactly
the complete factor joined to one of its two triangles. Therefore
\[
 t_{k-1}(G)=2,\qquad m=(k-4)+4=k,\qquad |V(G)|=|V(F)|+k-1>k.
\]
This graph is nonexceptional, since generalized odd wheels have at least
five large cliques. It attains~\eqref{eq:local} with $m<n$.
\end{proof}
This example establishes sharpness of the \emph{local} bound, not of the
global bound $n-k+2$. The latter differs by $n-m=|V(F)|-1$ here.

\subsection{Extremal recognition and open questions}
Corollary~\ref{cor:equality} turns saturation of~\eqref{eq:GM} into an
explicit structural conclusion. A graph in that extremal family has
exactly $k-3$ universal vertices, and deleting them leaves an odd cycle
of length at least five. These conditions also directly recognize the
family, without enumerating its large cliques. They do not recognize all
$k$-critical graphs.

For a nonexceptional graph with $t_q(G)>0$, put
$\delta=n-k+2-t_q(G)$. Equation~\eqref{eq:local-components} gives
\begin{equation}\label{eq:deficit}
 (n-m)+(c-1)(k-2)\le\delta.
\end{equation}
Thus a graph within $\delta$ of the nonexceptional bound has at most
$\delta$ vertices outside the large-clique union, and
$c\le1+\lfloor\delta/(k-2)\rfloor$. In particular, if $\delta<k-2$,
then the clique union is connected. Global equality requires $m=n$,
$c=1$, and local equality. Thus~\eqref{eq:deficit} controls the number of
uncovered vertices and the number of components. Whether the deficit can
also control edit distance to the family of generalized odd wheels remains open.

\begin{problem}\label{prob:second}
For which $(n,k)$ does a nonexceptional $n$-vertex $k$-critical graph
satisfy $t_{k-1}(G)=n-k+2$, and what are all such graphs?
\end{problem}
More precisely, when the relevant class is nonempty, define
\[
 M_k(n)=\max\{t_{k-1}(G): |V(G)|=n,\ G\text{ is }k\text{-critical}\}.
\]
If $n-k+3$ is odd and at least five, the generalized odd wheel exists,
so $M_k(n)=n-k+3$. If $n-k+3$ is even, Corollary~\ref{cor:even} only
gives $M_k(n)\le n-k+2$; equality is not established here. The same
sharpness issue remains for the nonexceptional class when $n-k+3$ is odd.

It would also be natural to classify local equality, to seek structural
stability beyond~\eqref{eq:deficit}, and to determine whether the
link-and-parity mechanism applies to other incidence systems. Any such
extension requires analogues of both link closure and the terminal
odd-zero-sum exclusion. The present proof does not require an edge
belonging to only one large clique, and it permits edges and vertices
outside the union~\eqref{eq:core}.

\appendix
\section{Global equality for chromatic number five}
This appendix gives an independent proof of the global equality
classification for $k=5$. At equality, the two-dimensional kernel of the
$K_4$ incidence matrix determines a partition of the vertices, and a forest
recording incidences between edges in the two parts forces $G$ to be a join.

Besides Lemmas~\ref{lem:St} and~\ref{lem:AZ}, the argument uses $t_4(G)\le n-2$
from~\cite{GM} and the zero-coverage case of the edge-clique bound
stated as Lemma~5 of~\cite{GM}: if an edge of a $5$-critical graph belongs
to no $K_4$, then $t_4(G)\le n-3$. As noted there, this case was first
proved by Su~\cite{Su}; K\'ezdy and Snevily~\cite{KS} subsequently proved
the general edge-coverage inequality.

Let $G$ be a $5$-critical graph on $n>5$ vertices. Suppose that $G$ is
not a generalized odd wheel and $t=t_4(G)\ge n-2$. Then $t=n-2$, every edge belongs to a $K_4$, and so
does every vertex. For an edge $f$ and a vertex $v$, let $d(f),\tau(v)$
count the $K_4$ containing them. Put $B=B_4(G)$. Lemma~\ref{lem:AZ} gives
\begin{equation}\label{eq:app-rank}
 \rank B=t=n-2,\qquad\dim\ker B=2.
\end{equation}

\subsection{A partition determined by the kernel}
Since $\sum_v\tau(v)=4t<4n$, choose $u$ with $\tau(u)\le3$.
Its neighborhood is not a clique: its degree is at least four, whereas
$G$ contains no $K_5$. Choose nonadjacent $v,w\in N(u)$.
The nonempty collections of $K_4$ through $uv$ and $uw$ are disjoint.
Thus $d(uv)+d(uw)\le3$, and some edge $e$ has $d(e)=1$.

In a proper four-coloring of $G-e$, let $a$ be the common color of the
endpoints of $e$, $b$ the color missing from its unique $K_4$, and $c,d$
the other two colors. All four classes are nonempty: otherwise
recoloring one endpoint with a new color would four-color $G$.
Put $P=C_a\cup C_b$, $Q=C_c\cup C_d$. Each $K_4$ has two vertices in
each part, so~\eqref{eq:app-rank} gives
\begin{equation}\label{eq:app-kernel}
 \ker B=\langle a_P,a_Q\rangle.
\end{equation}
The graphs $G[P]-e$ and $G[Q]$ are bipartite, whereas $G[P]$ is not:
otherwise their disjoint two-color palettes would four-color $G$.
Both $G[P]$ and $G[Q]$ are connected. Indeed, the two vertices of a
$K_4$ in a part are adjacent, so the indicator of any component of that
part is in $\ker B$. The only nonzero kernel vector supported within
that part is its full indicator, by~\eqref{eq:app-kernel}.

Repeating the construction for any edge $f$ with $d(f)=1$ recovers the
same unordered partition: its two nonzero, disjoint part indicators
must be $a_P,a_Q$, since the nonzero kernel vectors are
$a_P,a_Q,a_{V(G)}$. Its bipartite part is $Q$, so every such $f$ lies in
$G[P]$, and $G[P]-f$ is bipartite. Each such $f$ therefore belongs to
every odd cycle of $G[P]$. In particular, all cross edges have coverage
at least two.

\subsection{Exact coverage of the cross edges}
Fix $f$ with $d(f)=1$. It lies on an odd cycle of $G[P]$, hence is not a
bridge. Thus $G[P]-f$ and $G[Q]$ are connected bipartite graphs.
We justify in detail why $G-f$ has a unique four-coloring up to color
permutation.

Take any proper four-coloring $\varphi$ of $G-f$. It uses all four
colors, and the endpoints of $f$ share a color, say $a$. Since $f$
belongs to a unique $K_4$, say $T_f$, that clique has color multiplicities
$(2,1,1,0)$. Denote its missing color by $b$ and its other colors by $c,d$.
Every other $K_4$ is intact in $G-f$ and is rainbow. Therefore both
$C_a\cup C_b$ and $C_c\cup C_d$ meet every original $K_4$ in two vertices.
Their indicators are nonzero disjoint vectors in $\ker B$, and hence
their supports are $P,Q$ in some order by~\eqref{eq:app-kernel}.

The part $C_c\cup C_d$ is bipartite even in $G$, whereas $G[P]$ is not,
so $C_c\cup C_d=Q$ and $C_a\cup C_b=P$. Consequently every four-coloring
uses exactly two colors on each fixed part. A connected bipartite graph
has a unique bipartition up to exchange: once one vertex is assigned a
side, every other side is determined along a path. Apply this to
$G[P]-f$ and $G[Q]$. Their two bipartitions determine all four color
classes, proving the claimed uniqueness. Write them as $P_0,P_1,Q_0,Q_1$.

In a uniquely colorable graph, any two color classes induce a connected
graph~\cite{HHR}. Indeed, if their union were disconnected, interchanging
the two colors on one component would change the coloring partition. For each pair $P_i,Q_j$, the induced graph is
bipartite and connected, so it has at least $|P_i|+|Q_j|-1$ edges.
The deleted edge $f$ lies inside $P$, so these four pairs partition the
cross edges of $G$. With $m_\times=|E_G(P,Q)|$,
\begin{equation}\label{eq:crosslower}
 m_\times\ge\sum_{i,j\in\{0,1\}}(|P_i|+|Q_j|-1)=2n-4=2t.
\end{equation}
Each $K_4$ has four cross edges, each with coverage at least two. Hence
\begin{equation}\label{eq:crossupper}
 4t=\sum_{h\in E_G(P,Q)}d(h)\ge2m_\times.
\end{equation}
Equality holds throughout, and every cross edge has coverage exactly two.

\subsection{The odd incidence vertices}
For $p\in P$, form a multigraph on its neighbors in $Q$ by replacing
each $K_4$ containing $p$ by its $Q$-side edge; retain parallel edges.
At each vertex $z$, the degree is $d(pz)=2$. The multigraph is bipartite
and $2$-regular, so it has an even number $\tau(p)$ of edges.

Let $W$ be the vertices of odd $K_4$ incidence. It is a nonempty subset
of $Q$: the sum of all independent clique rows is nonzero. Each row has
even weight, so $|W|$ is positive and even, hence at least two.
For $z\in W$, replace each $K_4$ containing $z$ by its $P$-side edge.
This multigraph is again $2$-regular but has an odd number $\tau(z)$ of
edges. It contains an odd cycle, which is a simple odd cycle in $G[P]$;
a pair of parallel edges contributes only an even cycle.
Every coverage-one edge $f$ lies on this odd cycle. Its unique $K_4$,
$T_f$, must therefore contain $z$, and
\begin{equation}\label{eq:W}
 W\subseteq T_f\cap Q\qquad\text{whenever }d(f)=1.
\end{equation}
The right side has two vertices, so $W$ is exactly the endpoints of
an edge $g$, and every coverage-one edge has this same $Q$-side edge in
its unique $K_4$.

\subsection{An incidence forest forces the join}
Define a bipartite graph $L$ with parts $E(G[P])$ and $E(G[Q])$.
Each $K_4$ contributes an edge joining its two within-part edges.
The graph $L$ is simple and has no isolated vertices. If it contained
a cycle, the corresponding $K_4$ incidence vectors would sum to zero:
each within-part edge occurs twice, contributing both endpoints twice.
This contradicts row independence. Thus $L$ is a forest.

The degree in $L$ of the vertex for $h$ equals $d(h)$. Every coverage-one
edge is in $G[P]$, so every leaf is on the $P$ side. Equation~\eqref{eq:W}
makes all leaves adjacent to the same $Q$-side vertex $g$. Each tree
component has a leaf and hence contains $g$, so $L$ is connected.
Root this tree at $g$. If some vertex were at distance at least two,
a vertex at maximum distance would be a leaf whose neighbor is not $g$,
a contradiction. Hence $L$ is a star centered at $g$.
It follows that $E(G[Q])=\{g\}$, and connectivity yields $Q=V(g)$.

Every vertex of $P$ belongs to a $K_4$, hence is adjacent to both
vertices of $Q$. Thus $G=K_2\vee G[P]$.
Color additivity for joins gives $\chi(G[P])=3$. For every proper
subgraph $J\subsetneq G[P]$, the join $K_2\vee J$ is a proper subgraph
of $G$, so $2+\chi(J)\le4$. Thus every such $J$ is bipartite, proving
that $G[P]$ is $3$-critical. A $3$-critical graph is an odd cycle:
it contains an odd cycle, and criticality forces it to equal that cycle.
Since $n>5$, its length is at least five. This contradicts the choice
of $G$ and proves $t_4(G)\le n-3$.
\qed
\section*{AI Declaration}

We used ChatGPT to assist with the exploration of proof strategies and the preparation of this manuscript.  

\end{document}